\documentclass[11pt,letterpaper,leqno]{amsart}

\usepackage{amssymb,amsmath,amsthm,amsfonts,mathtools}
\usepackage[margin=1in,headheight=14pt]{geometry}

\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=magenta,linkcolor=blue,citecolor=magenta,
  pdftitle={Strip universality at cusps and double points of planar Coulomb gases},
  pdfauthor={Matthew Rosenzweig}]{hyperref}
\usepackage[capitalise]{cleveref}

\theoremstyle{plain}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\Crefname{thm}{Theorem}{Theorems}
\Crefname{lem}{Lemma}{Lemmas}
\Crefname{prop}{Proposition}{Propositions}
\Crefname{cor}{Corollary}{Corollaries}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cE}{\mathcal E}
\newcommand{\defeq}{\coloneqq}
\newcommand{\dd}{\,d}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\ii}{\mathrm i}
\newcommand{\cH}{\mathcal H}
\newcommand{\cP}{\mathcal P}
\newcommand{\cD}{\mathcal D}

\newcommand{\cK}{\mathcal K}
\newcommand{\bp}{\bar\partial}
\newcommand{\ph}{\widehat Q}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}
\newcommand{\loc}{\mathrm{loc}}

\newcommand{\dA}{\,dA}

\allowdisplaybreaks[2]
\title[Strip universality at cusps and double points]{Strip universality at cusps and double points\\ of planar Coulomb gases}
\author[M. Rosenzweig]{Matthew Rosenzweig}
\thanks{I am an ``author'' in the armchair sense: I directed the work, but OpenAI's Astra-6.3 wrote the paper.}
\thanks{M.R. was supported by NSF grants DMS-2441170, DMS-2345533, and DMS-2342349. This work was supported in part by a grant of access to OpenAI models through the ChatGPT for Academic Researchers program.}
\address{Matthew Rosenzweig, Carnegie Mellon University,\newline Department of Mathematical Sciences, Pittsburgh, PA}
\email{mrosenz2@andrew.cmu.edu}
\date{December 28, 2026}

\begin{document}
\begin{abstract}
We study the local statistics of the two-dimensional Coulomb gas at
inverse temperature two near a cusp or double point of the boundary
of the droplet. The center of the rescaling approaches the singularity
while remaining at a prescribed microscopic distance from the boundary.
We prove that the limiting point process is translation invariant in
the tangential direction and identify its correlation kernel. This
resolves the conjectures of Ameur, Kang, Makarov, and Wennman for free
confinement at cusps and double points and for hard confinement at
cusps. We also treat double points under hard confinement. More
generally, in both cases, local convergence in area of the rescaled
droplet to a strip suffices to determine the limiting process. Upon
restriction to any bounded Borel set, the convergence is in total
variation.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Consider a system of $N$ particles in the plane, which we identify
with $\C$, interacting via the Coulomb potential $-\log|\cdot|$ and
subject to a confining potential $Q$. We are interested in the local
statistics of a configuration $(Z_1,\ldots,Z_N)$ distributed according
to the Gibbs measure
\begin{equation}\label{eq:gas}
 \frac{1}{\cZ_N}\prod_{1\le j<k\le N}|Z_j-Z_k|^2
                      \prod_{j=1}^N e^{-NQ(Z_j)}\dA(Z_j),
 \qquad dA(Z)\defeq\frac1\pi\,dx\,dy,\quad Z=x+\ii y,
\end{equation}
where $\cZ_N$ is the partition function. With the convention that the
sum in the interaction energy is over unordered pairs, \eqref{eq:gas}
corresponds to inverse temperature $\beta=2$, for which the associated
point process is determinantal.

Let $\sigma$ denote the equilibrium measure associated to $Q$ and
$D\defeq\supp\sigma$ its support, called the \emph{droplet}. In the
interior of $D$, wherever $Q$ is $C^2$, we have $d\sigma=\Delta Q\dA$.
Here and throughout this note, we use the convention
$\Delta\defeq\partial\bp=\frac14\Delta_0$, where
$\partial=\frac12(\partial_x-\ii\partial_y)$ and $\Delta_0$ is the
usual Laplacian. Fix $p\in\partial D$ and suppose that $Q$ is $C^2$
and strictly subharmonic in a neighborhood of $p$. We set
\begin{equation}\label{eq:scale}
 c\defeq\Delta Q(p)>0,\qquad s_N\defeq\frac1{\sqrt{Nc}}.
\end{equation}
At a regular point $p$ of the boundary, $N\sigma(B_{s_N}(p))\to1/2$,
consistent with an interparticle distance of order $s_N$. Suppose,
however, that $p$ is the tip of an outward cusp of $D$ or a double
point at which two branches of the complement of $D$ are tangent.
Since $D$ has density zero at $p$, we have
\begin{equation}
           N\sigma(B_{R s_N}(p))=o(1),\qquad \forall R>0.
\end{equation}
One would thus expect to see no particles upon rescaling about $p$ by
$s_N^{-1}$. That this is indeed the case for \eqref{eq:gas} is a
theorem of Ameur, Kang, Makarov, and Wennman \cite[Theorem~1]{AKMW}
under the assumptions of that work.

The idea of \cite{AKMW} is to keep the scale $s_N$ and move the center
of the rescaling. Given $T>0$, let $a_N\in D$ be closest to $p$
subject to $\dist(a_N,\partial D)=Ts_N$. At a double~point,
we minimize separately on each of the two local branches
of $D$ at $p$, i.e., the components of
$(D\cap\overline{B_r(p)})\setminus\{p\}$ for $r>0$ sufficiently small.
We consider the point process
\begin{equation}\label{eq:move}
 \mathcal X_N\defeq\sum_{j=1}^N\delta_{z_j},
 \qquad z_j\defeq e^{-\ii\theta_N}\frac{Z_j-a_N}{s_N},
\end{equation}
where $\theta_N$ is chosen so that the imaginary axis is asymptotically
tangent to the two arcs of $\partial D$ meeting at $p$. In these
coordinates, the droplet converges locally to the strip
$\Sigma_T\defeq\{z\in\C:|\Rea z|\le T\}$.

To see the distinction between the two length scales involved, suppose
that the width of the droplet at distance $y$ along the common tangent
is asymptotic to $Ay^m$, where $A>0$ and $m>1$. As we show in
\cref{ssec:consequences},
\begin{equation}
      |a_N-p|\sim\left(\frac{2T s_N}{A}\right)^{1/m}\gg s_N.
\end{equation}
Thus, in the coordinates \eqref{eq:move}, the singularity tends to
infinity, while \emph{both} arcs of the boundary remain at distance
of order one from the origin. As we shall see, the order of contact
$m$ determines how fast $a_N$ approaches $p$, but plays no role in
the limiting point process.

\subsection{The conjectures of Ameur, Kang, Makarov, and Wennman}
To state the conjectures, we introduce the Ginibre kernel $G$ and the
entire functions $\gamma,F_T,F_T^{\rm h}$ given by
\begin{align}
 G(z,w)&=\exp\left(z\bar w-\tfrac12|z|^2-\tfrac12|w|^2\right),
 &
 \gamma(u)&=\frac{1}{\sqrt{2\pi}}e^{-u^2/2},\label{eq:G}\\
 F_T(u)&=\int_{-2T}^{2T}\gamma(u-t)\dd t,
 &
 F_T^{\rm h}(u)&=\int_{-2T}^{2T}\frac{\gamma(u-t)}{F_T(t)}\dd t .
 \label{eq:F}
\end{align}
Hereafter, all correlation kernels are with respect to $dA$.

In the case of \emph{free confinement}, i.e., \eqref{eq:gas} on $\C^N$,
Ameur, Kang, Makarov, and Wennman \cite[Theorems~2--4]{AKMW} showed
that, for $T$ sufficiently large, every subsequential limit of
\eqref{eq:move} is nontrivial. Under the additional assumption of
translation invariance in the imaginary direction, they deduced from
Ward's equation that the limiting one-point function is of the form
\begin{equation}
               R(z)=\int_J\gamma(2\Rea z-t)\dd t,
               \qquad\text{for some interval }J\subset[-2T,2T].
\end{equation}
Here, the fact that $J$ is an interval follows from the classification
of Ameur, Kang, and Makarov \cite[Theorem~1.6]{AKM}. The conjecture
of \cite[p.~12]{AKMW} is that every limit is translation invariant in
this direction and that one obtains the \emph{full} interval
$J=[-2T,2T]$.

In the case of \emph{hard confinement}, one conditions the particles
to lie in $D$. At a cusp, the conjecture of \cite[Section~1.9,
p.~17]{AKMW} is that every subsequential limit is translation invariant
in the imaginary direction and is determined by the one-point function
\begin{equation}
                R(z)=\ind_{\Sigma_T}(z)F_T^{\rm h}(2\Rea z).
\end{equation}
In this case, the classification of solutions to Ward's equation
in \cite[Theorem~6]{AKMW} assumes, in addition to translation
invariance, a representation as a Gaussian convolution.

Our main result answers both conjectures in the affirmative for
\emph{every} $T>0$. We also obtain the hard confinement limit at
double points.

\subsection{Statement of the main result}\label{ssec:hyp}
For free confinement, we assume that
$Q:\C\to\R\cup\{+\infty\}$ is lower semicontinuous, finite on a nonempty
open set, and
\begin{equation}\label{eq:growth}
 \liminf_{|Z|\to\infty}\frac{Q(Z)}{\log |Z|^2}>1.
\end{equation}
Under these assumptions, there is a unique minimizer $\sigma$ of
\begin{equation}\label{eq:eq}
 \cE_Q(\mu)\defeq\int Q\dd\mu-\iint\log|Z-W|\dd\mu(Z)\dd\mu(W)
\end{equation}
among compactly supported probability measures on $\C$
(see \cite[Theorem~I.1.3]{ST} with weight $e^{-Q/2}$).
We further assume that $Q$ is $C^2$ in a neighborhood of $\partial D$.

For hard confinement, one can either restrict \eqref{eq:gas} to $D^N$
and renormalize, or start with a compact set $D$ of positive area
and a function $Q$ of class $C^2$ in a neighborhood of $D$ such that
\begin{equation}\label{eq:local}
             d\sigma=\ind_D\Delta Q\dA
\end{equation}
is a probability measure minimizing \eqref{eq:eq} among probability
measures supported on $D$. Following \cite[Section~1.9]{AKMW}, we
call such a $D$ a \emph{local droplet} of $Q$, allowing here for $C^2$
regularity. Hedenmalm and Makarov \cite[Section~5]{HM} introduced local
droplets as supports of equilibrium measures for localized potentials.
In the formulation above, $D$ may strictly contain $\supp\sigma$.
We do not assume that $Q$ admits an extension to $\C$ having $D$ as
its droplet.

\begin{thm}[Cusps and double points]\label{th:akmw}
Assume the preceding hypotheses on $Q$ and $D$.
Let $p\in\partial D$ satisfy \eqref{eq:scale} and be a cusp or double
point in the sense of \cite[Section~1.4]{AKMW}. In the case of a
double point of a local droplet \eqref{eq:local}, suppose in addition
that $p\in\supp\sigma$. More generally, one may replace the geometric
and support assumptions at $p$ by \eqref{eq:arcs} below.

For every $T>0$ and every choice of the minimizers $a_N$, the point
process \eqref{eq:move} converges in law as $N\to\infty$ to the
determinantal point process with correlation kernel
\begin{align}
 K_T^{\rm f}(z,w)&=G(z,w) F_T(z+\bar w)
                  &&\text{in the free case},\label{eq:free}\\
 K_T^{\rm h}(z,w)&=\ind_{\Sigma_T}(z)\ind_{\Sigma_T}(w)
                     G(z,w) F_T^{\rm h}(z+\bar w)
                  &&\text{in the hard case}.\label{eq:hard}
\end{align}
Moreover, for every bounded Borel subset of $\C$, the laws of the
processes restricted to this set converge in total variation.
For every $k\ge1$, the $k$-point functions converge
in $L^1_{\loc}(\C^k)$. The convergence is locally uniform on $\C^k$
in the free case and on $(\C\setminus\partial\Sigma_T)^k$ in the hard case.
\end{thm}

More precisely, the geometric assumption we use is that, up to a
translation and rotation, $p=0$ and the chosen branch of $D$ is
locally of the form
\begin{equation}\label{eq:arcs}
 \begin{gathered}
  f_-(y)\le x\le f_+(y),\qquad 0<y<y_0,\qquad f_-(y)< f_+(y),\\
  f_\pm\in C^1([0,y_0)),\qquad f_\pm(0)=f_\pm'(0)=0 .
 \end{gathered}
\end{equation}
Locally, $D$ consists of the origin and one such branch at a cusp,
or two such branches on opposite sides with the same tangent at a
double point. In particular, the result for hard confinement applies
to $(3,2)$-cusps of local droplets.

The condition $p\in\supp\sigma$ follows from \eqref{eq:arcs}, since
$\Delta Q>0$ near $p$ and $|D\cap B_r(p)|>0$ for every $r>0$.
To see why it matters in the definition of a double point, consider
$Q(Z)=|Z-2|^2$ and $D=\overline{B_1(2)}\cup[-1,1]$. The equilibrium
measure for $Q$ is normalized area on the disc. Hence, $D$ satisfies
\eqref{eq:local}, and adding the segment leaves the hard confinement
law unchanged. In a small disc about the origin, the complement of
$D$ consists of two half-discs with a common diameter, yet there is
no sequence of interior points of $D$ tending to the origin.

Let us make two observations concerning \eqref{eq:free} and
\eqref{eq:hard}. First, replacing $(z,w)$ by $(z+\ii h,w+\ii h)$,
$h\in\R$, multiplies either kernel by $e^{-\ii h\Rea z}e^{\ii h\Rea w}$.
These factors cancel in the determinants defining the correlation
functions, yielding the desired translation invariance. Second,
although the one-point functions differ even in the interior of the
strip, we have
\begin{equation}\label{eq:mass}
 \int_{\R}K_T^{\rm f}(x,x)\dd x
   =\int_{-T}^T K_T^{\rm h}(x,x)\dd x=2T.
\end{equation}
Indeed, $\int_\R\gamma(2x-t)\dd x=1/2$, whereas the integral over
$[-T,T]$ is $F_T(t)/2$. The factor $1/F_T(t)$ in \eqref{eq:F}
therefore compensates for the restriction to the strip separately
at each frequency $t$. For the role of the integral of the one-point
function across the strip in determining the limiting process, see
Ameur and Byun \cite[Theorems~3.8 and~8.4]{AB}.

\subsection{Prior work}
Kr\"uger, Lee, and Yang \cite[Theorem~1.2, (1.15)]{KLY} proved the
free confinement conjecture for a double point
formed by two merging circles, as also observed by Ameur
\cite[Section~1.4]{A}. In that model, setting
$X=-(b_c+\sqrt c)Y^2/2$ at criticality amounts to centering midway
between the two arcs. With $T=(b_c-\sqrt c)Y^2/(2\sqrt 2)$, their
difference of error functions gives \eqref{eq:free} up to a phase,
after multiplication by $\pi t_c$ to pass from $K_{n,N}/n$ to
$\pi K_{n,N}/N$. Varying $Y$ yields every $T>0$.

The kernel \eqref{eq:free} goes back to the work of Fyodorov,
Khoruzhenko, and Sommers \cite[(7)--(8)]{FKS} on weak
non-Hermiticity. See also Akemann, Cikovic, and Venker
\cite[Theorem~3 and Remark~4]{ACV} and Ameur and Byun
\cite[Theorems~1.4 and~1.7]{AB}. For the complex Wishart ensemble,
Byun and Noda \cite[Theorem~1.3(i)]{BN} extended the bulk limit
of \cite[Theorem~1.7]{AB} to all real parameters $\nu>-1$.
In the almost-Hermitian regime, the potential depends on $N$ and the
droplet collapses onto a subset
of the real line. Under assumptions including translation invariance
and convergence of the integral of the one-point function across the
strip, Ameur and Byun \cite[Theorem~8.4]{AB} also obtained the
one-point function for hard confinement.

More recently, Ameur \cite[Theorems~1.2 and~1.4]{A} proved
universality of both kernels for almost-Hermitian potentials of the
form $Q_n(x+\ii y)=V(x)+ny^2/(2c(x)^2)$. Here $V$ and $c$ are real
analytic near the support of the equilibrium measure $\sigma_V(x)\dd x$
on $\R$, with $c>0$. At an interior point $p$ of this support
with $\sigma_V(p)>0$, he assumes in addition that the exterior
conformal map extends univalently across the upper boundary arc
to $B_{\eps_n}(p)$, with
$n\eps_n\to\infty$ (condition $(\dagger)$ of \cite{A}).
Taking $T=\pi c(p)\sigma_V(p)$ and $(\zeta,\eta)=(\ii z,\ii w)$
in his notation gives precisely \eqref{eq:free} and \eqref{eq:hard},
including the restriction to the strip in \cite[(1.16)]{A}.

Already in the early 1980s, Forrester and Smith \cite{FS} and
Forrester, Jancovici, and Smith \cite{FJS} computed the one- and
two-point functions of a two-dimensional one-component plasma
confined to an infinite strip.
In the almost-circular regime, where the droplet is a thin annulus,
Ameur and Byun \cite[Theorem~1.9]{AB} obtained the free confinement
profile. Byun and Seo \cite[Theorems~1.1, 2.1, and~2.2]{BS} obtained
both \eqref{eq:free} and \eqref{eq:hard}. They noted that, to their
knowledge, this was the first example in which the one-point function
conjectured in \cite[Section~1.9]{AKMW} for hard confinement at a cusp
arose as a scaling limit.
In fact, they allowed for different confinement parameters at the
two boundary circles. We give the precise correspondence following
\cref{th:main}.

In the problem considered here, the droplet is fixed. It is the
approach of $a_N$ to the singularity that makes the width of the
droplet comparable to $s_N$.

At regular boundary points, Hedenmalm and Wennman \cite{HW} proved
universality for free confinement by obtaining asymptotics for planar
orthogonal polynomials. For hard confinement, Ameur
\cite[Theorem~1]{A18} treated radially symmetric potentials.
Cronvall and Wennman \cite[Theorems~B and~C]{CW} proved universality
in both cases under analyticity assumptions allowing for finitely
many boundary components. What we call hard confinement corresponds to the
\emph{soft/hard edge} of \cite{CW}.

\subsection{Method of proof}\label{ssec:method}
Following Cronvall and Wennman \cite{CW} and Ameur \cite{A}, we study
the extremal problem for the norm of point evaluation on the space
of weighted polynomials of degree $<N$.
For simplicity, let us consider the case of the strip $\Sigma_T$.
Up to multiplication by a nonvanishing entire function, we expect
the limiting space to consist of the functions
\begin{equation}
 g(z)=\int_{-2T}^{2T} e^{tz}b(t)\dd t,\qquad b\in L^2([-2T,2T]).
\end{equation}
There are two difficulties in identifying this space.

First, to show that the Fourier transform of $y\mapsto g(x+\ii y)$
is supported in $[-2T,2T]$, we need a growth estimate \emph{outside}
the strip.
For hard confinement, we only control the norm on the droplet. Even
for the limiting strip, an $L^2$ bound with Gaussian weight on
$\Sigma_T$ gives no such control for arbitrary entire functions.
Indeed, $|e^{j(z-T)}|\le1$ on $\Sigma_T$ for every $j\ge1$, whereas
$|e^{j(z-T)}|\to\infty$ at every point to its right. We exploit the
degree constraint by bounding the Dirichlet integral on $\C$ of a
truncation of the logarithm of the weighted polynomial. By the
scale invariance of this integral in dimension two, we lose at most a
polynomial factor in the pointwise estimate, which does not affect
the Fourier support.

Second, this inclusion alone does not rule out a proper subinterval
of $[-2T,2T]$. To obtain the full interval, we approximate $g$ for
\emph{every} $b\in C_c^\infty((-2T,2T))$. As in the approximation of
reproducing kernels by Cronvall and Wennman
\cite[Sections~2.3 and~3.4]{CW} and Ameur \cite[Lemmas~3.7 and~4.6]{A},
we multiply by a cutoff and solve a $\bp$ equation to correct the error.
The difficulty is that the potential enforcing the degree constraint
is harmonic outside the droplet, where the derivative of the cutoff
need not vanish (cf.~\cite[p.~9]{CW}). Thus, we cannot directly apply
H\"ormander's estimate. Ameur, Hedenmalm, and Makarov
\cite[(4.18)--(4.20)]{AHM} obtained strict subharmonicity while
retaining the degree constraint by decreasing the coefficient of the
obstacle and adding a suitable multiple of $\log(1+|z|^2)$.

Here, for a cutoff varying on $R\le |z|\le2R$ with gradient $O(R^{-1})$,
a lower bound of order $R^{-2}$ for the Laplacian on this annulus
suffices. The point is to obtain this bound by a perturbation of the
potential bounded independently of $R$ and $N$. To this end, we
average a logarithmic correction over the intersection of the
rescaled droplet with a rectangle of fixed width and length $R$
contained in the strip. For each fixed $R$, the fraction of the
rectangle occupied by the droplet tends to one as $N\to\infty$.

Both arguments use only local convergence in area of the rescaled
droplet. In \cref{sec:strip}, we state a general result under this
assumption and deduce \cref{th:akmw} from it. The proof of the
general result occupies the remainder of the note. We prove the
upper bound for the norm of point evaluation in \cref{sec:compact}
and the reverse bound in \cref{sec:recovery}.

\subsection*{Statement on AI use}
The author used OpenAI's Astra-6.3 in ChatGPT and Codex to develop
and check mathematical arguments, to search the literature, and to
draft and revise this note. Opus 5.6
and Gemini Carbon 4 were used to review an earlier draft.

\section{Universality at cusps and double points}\label{sec:strip}

\subsection{The rescaled droplet and boundary confinement}\label{ssec:rescale}
Let $Q,D$ be as in \cref{ssec:hyp} and let $p\in\partial D$ satisfy
\eqref{eq:scale}. We allow for arbitrary centers $a_N\to p$, possibly
outside $D$, and angles $\theta_N\in\R$. We set
\begin{equation}\label{eq:DN}
 \zeta_N(z)=a_N+s_N e^{\ii\theta_N}z,\qquad
 D_N=\{z: \zeta_N(z)\in D\}.
\end{equation}
Given a closed interval $I\subset\R$ with nonempty interior, possibly
a half-line or $\R$ itself, we set
\begin{equation}
 S_I=\{x+\ii y:x\in I\},\qquad d_I(x)=\dist(x,I).
\end{equation}
Our only assumption on the geometry of $D_N$ is that
\begin{equation}\label{eq:area}
 \lim_{N\to\infty}|(D_N\mathbin{\triangle} S_I)\cap B_R|=0
                  \qquad\text{for every }R<\infty .
\end{equation}
Here, $B_R(z)$ denotes the open disc of radius $R$ centered at $z$,
$B_R\defeq B_R(0)$, and $|E|\defeq\int_E dA$. In particular, we do
not assume that $D_N$ contains any fixed disc for all sufficiently
large $N$. For a local droplet, \eqref{eq:area} implies $p\in\supp\sigma$.
Indeed, for $R$ such that $|S_I\cap B_R|>0$,
\begin{equation}
 \sigma(B_{Rs_N}(a_N))\ge \tfrac c2 s_N^2|D_N\cap B_R|>0
\end{equation}
for $N$ sufficiently large, by \eqref{eq:local} and the continuity of
$\Delta Q$ at $p$.

We next specify the confinement of the particles. Suppose first that
$D$ is the droplet for the unrestricted problem.
We denote by $\ph$ the logarithmic potential of $\sigma$, normalized
so that
\begin{equation}\label{eq:pot}
 \ph(Z)=\ell+2\int\log |Z-W|\dd\sigma(W),\qquad
 \int(\ph-Q)\dd\sigma=0.
\end{equation}
As recalled in \cref{sec:pot}, $\ph=Q$ a.e.\ on $D$ and
$\ph\le Q$ a.e.\ on $\C$. Following Ameur, Kang, and Seo \cite{AKS},
we vary the confinement outside $D$ by replacing $Q$ with
\begin{equation}\label{eq:aks}
 Q^{(\lambda)}=\ph+\lambda(Q-\ph),\qquad 0<\lambda<\infty.
\end{equation}
We keep the exponent two in the Vandermonde factor throughout, which
corresponds to $\beta=1$ in the convention of \cite{AKS}. Given
$\lambda_N\in(0,\infty]$ converging to $\lambda\in[0,\infty]$, we set
\begin{equation}\label{eq:wn}
 w_N=\begin{cases}
   e^{-NQ^{(\lambda_N)}}& \lambda_N<\infty,\\
   \ind_D e^{-NQ}&\lambda_N=\infty .
 \end{cases}
\end{equation}
The choices $\lambda_N=1$ and $\lambda_N=\infty$ correspond to free
and hard confinement, respectively. For a prescribed local droplet
\eqref{eq:local}, we only consider $\lambda_N=\infty$ and define
$\ph$ by \eqref{eq:pot} with the constrained equilibrium measure.

We emphasize that $\lambda_N$ may tend to zero arbitrarily fast.
One cannot, however, take $\lambda_N=0$ at fixed $N$. Fixing $N-1$
distinct particles and using $\ph(Z)=2\log|Z|+O(1)$ at infinity, we have
\begin{equation}
 e^{-N\ph(Z_N)}\prod_{j=1}^{N-1}|Z_N-Z_j|^2\asymp |Z_N|^{-2},
 \qquad |Z_N|\to\infty,
\end{equation}
so that the partition function diverges logarithmically.

\subsection{A general universality theorem}\label{ssec:general}
For $z=x+\ii y$ and $t\in 2I^\circ\defeq\{2u:u\in I^\circ\}$, let
\begin{align}
 m_\lambda(z)&=e^{-|z|^2+2(1-\lambda)d_I(x)^2},
 &
 J_\lambda(t)&=\int_{\R} e^{2tx-2x^2+2(1-\lambda)d_I(x)^2}\dd x
                   \quad(0\le\lambda<\infty),\label{eq:J}\\
 m_\infty(z)&=\ind_{S_I}(z)e^{-|z|^2},
 &
 J_\infty(t)&=\int_I e^{2tx-2x^2}\dd x . \label{eq:Jinfty}
\end{align}
We suppress the dependence on $I$. For $\lambda>0$, $J_\lambda$ is
also finite at the finite endpoints of $2I$. We have
\begin{equation}\label{eq:compareJ}
 0<J_\infty(t)\le J_\lambda(t)\le J_0(t)<\infty,
 \qquad t\in 2I^\circ.
\end{equation}
Indeed, if $b=\sup I<\infty$, the exponent in $J_0$ equals
$2(t-2b)x+2b^2$ for $x>b$, and $t<2b$. Similarly, if $a=\inf I>-\infty$,
the exponent equals $2(t-2a)x+2a^2$ for $x<a$, and $t>2a$.

\begin{thm}[Local convergence in area]\label{th:main}
Let $Q$ and $D$ be as in \cref{ssec:hyp}, $p\in\partial D$ with
$\Delta Q(p)>0$, and $a_N\to p$. Suppose that \eqref{eq:area} holds
for the sets $D_N$ defined by \eqref{eq:DN}. Let $\lambda_N\in(0,\infty]$
tend to $\lambda\in[0,\infty]$, with $\lambda_N=\infty$ for every $N$
in the case of a separately prescribed local droplet \eqref{eq:local}.

Then, for the Gibbs measure \eqref{eq:gas} with weight $w_N$ given by
\eqref{eq:wn} and corresponding partition function, the point process
\eqref{eq:move} converges in law to the
determinantal point process with correlation kernel
\begin{equation}\label{eq:kernel}
 \cK_\lambda(z,w)=
 \frac{\sqrt{m_\lambda(z)m_\lambda(w)}}{2}
 e^{-(z^2+\bar w^2)/2}
 \int_{2I^\circ}\frac{e^{t(z+\bar w)}}{J_\lambda(t)}\dd t.
\end{equation}
The convergence is in total variation upon restriction to any bounded
Borel set.
For each $k\ge1$, the $k$-point functions converge in
$L^1_{\loc}(\C^k)$, and locally uniformly if $\lambda<\infty$.
\end{thm}

The result holds along any subsequence on which the stated limits
exist. We record a further consequence of the proof for use in
\cref{sec:centers}. Suppose that $\lambda_N=\infty$ for every $N$.
If $\ind_{D_N}\to\ind_{S_I}$ locally uniformly on
$\C\setminus\partial S_I$, then the $k$-point functions converge
locally uniformly on $(\C\setminus\partial S_I)^k$ (see
\cref{ssec:processes}).

For $I=\R$, we recover $G$ for every $\lambda$. If $D$ is
locally the closure of a $C^1$ domain near $p$, taking $a_N=p$ and
orienting the real axis in the direction of the outward normal yields
$I=(-\infty,0]$. Under the $C^2$ assumptions on $Q$ in
\cref{ssec:hyp}, we thus recover the limits of
Hedenmalm and Wennman \cite{HW} for free confinement and Cronvall
and Wennman \cite[Theorems~B and~C]{CW} for both free and hard
confinement. For fixed $\lambda_N=\lambda\in(0,\infty)$, Ameur,
Kang, and Seo \cite[Theorem~1.2]{AKS} obtained this half-plane limit
under radial symmetry or their assumptions (P1) and (P2).

Let us check that \eqref{eq:kernel} agrees with the kernels of
\cref{th:akmw}. Completing the square, we obtain
\begin{equation}\label{eq:twoJ}
 J_1(t)=\sqrt{\pi/2}\,e^{t^2/2},
 \qquad \frac{J_\infty(t)}{J_1(t)}=\int_{2I}\gamma(t-u)\dd u .
\end{equation}
In particular, $\inf_{t\in 2I^\circ}J_\infty(t)/J_1(t)>0$. Indeed,
there exists $\delta>0$ such that for every $t\in 2I^\circ$, either
$[t-\delta,t]$ or $[t,t+\delta]$ is contained in $2I$, so the ratio
is bounded from below by $\int_0^\delta\gamma(u)\dd u$. Since
\begin{equation}
 \frac{e^{-(|z|^2+|w|^2+z^2+\bar w^2)/2+t(z+\bar w)}}{2J_1(t)}
                       =G(z,w)\gamma(z+\bar w-t),
\end{equation}
taking $I=[-T,T]$ in \eqref{eq:kernel} yields \eqref{eq:free} for
$\lambda=1$ and, using $J_\infty(t)=J_1(t)F_T(t)$, \eqref{eq:hard}
for $\lambda=\infty$.

For $I=[-T,T]$, setting $\rho=4T$ and $c_1=c_2=\lambda$ in the
notation of Byun and Seo \cite[(2.6)--(2.9)]{BS}, we have
$\Phi^{(\mathbf c)}(t)=2e^{-t^2/2}J_\lambda(t)$ by the change of
variables $u=2x$ in \eqref{eq:J}. Hence, for $0<\lambda<\infty$,
\eqref{eq:kernel} agrees with the kernel following Theorem~2.1 of
\cite{BS}. Their formula (2.16) with $\tau_1=0$ and $\tau_2=1$ gives the
one-point function in the hard case.

For $I=(-\infty,0]$, let $F(t)=\int_t^\infty\gamma(u)\dd u$.
As observed in \cite[Section~1.10]{AKMW}, the hard confinement
profile appears in the work of Smith \cite{Sm}. Its value at the wall was
computed by Jancovici \cite{J}.
Since $F'=-\gamma$, $F(0)=1/2$, and $F(-\infty)=1$, we have
$\cK_1(0,0)=1/2$, while
\begin{equation}\label{eq:edge}
 \lim_{x\uparrow0}\cK_\infty(x,x)
    =\int_{-\infty}^0\frac{\gamma(t)}{F(t)}\dd t=\log 2 .
\end{equation}

\subsection{Proof of Theorem~\ref{th:akmw}}\label{sec:centers}

To deduce \cref{th:akmw} from \cref{th:main}, we need to locate both
arcs relative to $a_N$. The constraint $\dist(a_N,\partial D)=Ts_N$
only specifies the smaller of the two distances. We show that the
minimality of $|a_N-p|$ forces $a_N$ to be equidistant from the two arcs.

\begin{lem}\label[lem]{lem:depth}
Assume \eqref{eq:arcs}, with $p=0$. For all sufficiently small
$\delta>0$, there exists a minimizer $a_\delta=(x_\delta,y_\delta)$
of $|a|$ on the chosen branch subject to $\dist(a,\partial D)=\delta$.
Every such minimizer satisfies
\begin{equation}\label{eq:sides}
 \delta=o(y_\delta),\qquad
 f_\pm(y_\delta)-x_\delta=\pm\delta+o(\delta)
                            \quad\text{as }\delta\downarrow0 .
\end{equation}
\end{lem}
\begin{proof}
Along the graph of $(f_++f_-)/2$, the distance to $\partial D$ is
continuous, strictly positive for $y>0$, and tends to zero as
$y\downarrow0$. Thus, for any sufficiently small $r>0$, the constraint
set on the chosen branch meets $B_{r/2}$ for all sufficiently small
$\delta>0$. Its intersection with $\overline{B_r}$ is compact, and
any competitor outside $\overline{B_r}$ is farther from the origin.
Hence, a minimizer exists. Since $r$ can be taken arbitrarily small,
every such $a_\delta$ tends to $0$ as $\delta\downarrow0$.
Since $f_\pm(y)=o(y)$, we have
\begin{equation}
 x_\delta=o(y_\delta),\qquad
 \delta\le f_+(y_\delta)-f_-(y_\delta)=o(y_\delta).
\end{equation}
In particular, every nearest boundary point lies on one of the two
graphs at positive height.

Suppose, by contradiction, that all the nearest points lie on the
left graph. For each such point $b$, $(a_\delta-b)/\delta$ is the
inward unit normal, hence equals $(1,0)+o(1)$ uniformly as
$\delta\downarrow0$. Taking $v=(1,-1)$, we have for all sufficiently
small $\delta$,
\begin{equation}
     (a_\delta-b)\cdot v>0,\qquad a_\delta\cdot v=x_\delta-y_\delta<0 .
\end{equation}
We claim that $\dist(a_\delta+hv,\partial D)>\delta$ for all
sufficiently small $h>0$. Otherwise, there exist $h_j\downarrow0$
and $b_j\in\partial D$ such that
\begin{equation}
 \delta^2\ge|a_\delta+h_jv-b_j|^2
       \ge\delta^2+2h_j(a_\delta-b_j)\cdot v+h_j^2|v|^2.
\end{equation}
Passing to a subsequence, $b_j\to b$ for some nearest point $b$,
whence $(a_\delta-b)\cdot v\le0$, a contradiction.

On the other hand, $|a_\delta+hv|<|a_\delta|$ for $h>0$ sufficiently
small. Following the segment from $a_\delta+hv$ to the origin up to
its first intersection with $\partial D$, we obtain by continuity
a point on the same branch satisfying the constraint and closer to
the origin than $a_\delta$. This contradicts minimality. If all the
nearest points were on the right graph, we would obtain the same
contradiction with $v=(-1,-1)$.

Let $(f_\pm(y_\pm),y_\pm)$ be a nearest point on each graph. By the
formula for the unit normal and $|y_\pm-y_\delta|\le\delta$,
\begin{equation}
 f_\pm(y_\delta)-x_\delta
 =\pm\frac{\delta}{\sqrt{1+f_\pm'(y_\pm)^2}}
   +O\left(\delta\sup_{|y-y_\delta|\le\delta}|f_\pm'(y)|\right)
 =\pm\delta+o(\delta),
\end{equation}
which completes the proof.
\end{proof}

\begin{proof}[Proof of \cref{th:akmw}]
We first verify \eqref{eq:arcs} under the assumptions of
\cite[Section~1.4]{AKMW}. At a cusp, the tangential and normal
components of the real analytic parametrization in \cite[(1.3)]{AKMW}
vanish to order two and order strictly greater than two, respectively.
Orienting the tangent so that $y>0$ and using the signed square root
of $y$ as parameter, we obtain the two graphs $x=g(\pm\sqrt y)$,
where $g$ is real analytic and $g(t)=O(t^3)$. The odd part of $g$
cannot vanish identically by injectivity of the parametrization of
the Jordan arc. Thus, for all sufficiently small $y>0$, the graphs
are strictly separated, their slopes tend to zero as $y\downarrow0$,
and $D$ lies between them.

At a double point, we understand the two Jordan domains in
\cite[Section~1.4]{AKMW} to be the two components of $B_r(p)\setminus D$
for $r>0$ sufficiently small. Their boundaries are regular analytic
arcs near $p$. The tangent lines at $p$ coincide,
since otherwise the domains would intersect. Taking the common tangent
to be vertical, we obtain two analytic graphs in $y$, with the domains
on opposite sides. If the difference of the graphs had zeros accumulating
at $0$, it would vanish identically near $0$ by analyticity. Then $D$
would have zero area near $p$, contradicting $p\in\supp\sigma$.
Indeed, $\sigma$ is absolutely continuous near $p$ by \eqref{eq:local}
for a local droplet and by \cref{lem:density} below in the unrestricted
case. The proof of this fact is independent of \eqref{eq:area}. This proves \eqref{eq:arcs} on both sides of $p$.

Let $\delta=Ts_N$ and $a_\delta=a_N$. By \cref{lem:depth} and the
mean value theorem, for every fixed $R>0$,
\begin{equation}\label{eq:uniformsides}
 \sup_{|v|\le R}
 \left|\frac{f_\pm(y_\delta+s_Nv)-x_\delta}{s_N}
                \mp T\right|
 \le o(1)+R\sup_{|y-y_\delta|\le Rs_N}|f_\pm'(y)|=o(1).
\end{equation}
Since $y_\delta/s_N\to\infty$, only the chosen branch meets a fixed
rescaled disc for $N$ sufficiently large. Thus, \eqref{eq:uniformsides}
implies $\ind_{D_N}\to\ind_{\Sigma_T}$ locally uniformly off
$\partial\Sigma_T$, even after rotations through angles tending to
zero modulo $\pi$, since $-\Sigma_T=\Sigma_T$. This gives
\eqref{eq:area} by dominated convergence. Applying \cref{th:main}
with $I=[-T,T]$ and using \eqref{eq:twoJ}, we obtain the desired
limits. For hard confinement, the locally uniform convergence of the
$k$-point functions off the boundary follows from the observation
immediately following \cref{th:main}.
\end{proof}

Under \eqref{eq:arcs}, the choice of axes in \eqref{eq:move} uses
only the common tangent at $p$ and requires no regularity of the
bisectrix. To compare with the conventions of \cite{AKMW}, we now
return to the real analytic parametrizations used above.
For hard confinement, placing the tip on the positive imaginary axis,
as in \cite[Section~1.9]{AKMW}, amounts to a rotation by $\pi+o(1)$
since $x_\delta=o(y_\delta)$. For free confinement, the imaginary
axis in \cite[(1.11)]{AKMW} is tangent to the bisectrix. By the
expansions above, $|f_\pm''(y)|=O(1/y)$. For $|y-y_\delta|\le2\delta$,
we have $|f_\pm(y)-x_\delta|=O(\delta)$ by \eqref{eq:sides} and the
mean value theorem. Since $\delta=o(y_\delta)$, we obtain
\begin{equation}
 \frac{d^2}{dy^2}\big((f_\pm(y)-x_\delta)^2+(y-y_\delta)^2\big)
 =2+2f_\pm'(y)^2+2(f_\pm(y)-x_\delta)f_\pm''(y)=2+o(1).
\end{equation}
Thus, the nearest point on each side is unique and depends smoothly
on the center by the implicit function theorem. Writing $d_\pm$ for
the distances to the two graphs, we have
$\nabla(d_--d_+)(a_\delta)=(2,0)+o(1)$ by the formulas for the inward
normals. It follows that the tangent to $\{d_-=d_+\}$ tends to the
vertical line.

Finally, the change of scale in \cite[(1.11)]{AKMW} multiplies the
rescaled points by $\kappa_N\defeq(\Delta Q(a_N)/c)^{1/2}\to1$.
Thus, the $k$-point function $\rho_{N,k}$ is replaced by
$\kappa_N^{-2k}\rho_{N,k}(\cdot/\kappa_N)$. By continuity of the
limit, this preserves locally uniform convergence on $\C^k$ in
the free case and on $(\C\setminus\partial\Sigma_T)^k$ in the hard
case. It also preserves $L^1_{\loc}$ convergence. Indeed,
$\kappa_N^{-1}B_R\subset B_{2R}$ for $N$ large, and dilations act
continuously on $L^1$ by approximation by continuous functions of
compact support.

For convergence in total variation on $B_R$, we may first restrict
both processes to $B_{2R}$, then dilate by $\kappa_N$ and restrict
to $B_R$. Since these operations do not increase the total variation
distance, it suffices to check continuity under dilation for the law
of the limiting process restricted to $B_{2R}$. For $k\ge1$, the law
of the $k$ points, ordered uniformly at random and weighted by the
probability of having exactly $k$ points, is dominated by $1/k!$
times the $k$-th factorial moment measure. It thus has an $L^1$
density, to which the preceding argument applies. The empty
configuration is unchanged, and the claim follows by summing over
$k$, since the masses of these measures are summable. Restricting
once more gives the assertion for every Borel subset of $B_R$.

\subsection{Further consequences of the universality theorem}\label{ssec:consequences}

If $f_+(y)-f_-(y)\sim Ay^m$, we may prescribe the center directly
in terms of the two graphs, even outside $D$.

\begin{cor}\label[cor]{cor:width}
Assume the field and confinement hypotheses of \cref{th:main}.
Let $p\in\partial D$ satisfy \eqref{eq:scale} and \eqref{eq:arcs}, with
$f_+(y)-f_-(y)=A y^m(1+o(1))$ for $A>0$, $m>1$.
If $y_N/s_N^{1/m}\to\alpha>0$ and
$x_N=\tfrac12(f_++f_-)(y_N)+us_N+o(s_N)$, $u\in\R$, then in the
coordinates of \eqref{eq:arcs}, the limiting kernel at $(x_N,y_N)$
is given by \eqref{eq:kernel} with $I=[-A\alpha^m/2-u,A\alpha^m/2-u]$.
\end{cor}
\begin{proof}
Since $s_N=o(y_N)$ and $f_\pm'(0)=0$, we have, uniformly for $v$ in
bounded sets,
\begin{align}
 \frac{f_\pm(y_N+s_Nv)-x_N}{s_N}
  &=\frac{f_\pm(y_N)-x_N}{s_N}+o(1)\notag\\
  &=\pm\frac{f_+(y_N)-f_-(y_N)}{2s_N}-u+o(1)
  \longrightarrow \pm\frac{A\alpha^m}{2}-u .
\end{align}
This gives \eqref{eq:area}, and the conclusion follows from
\Cref{th:main}.
\end{proof}

For the centers of \cref{th:akmw}, \eqref{eq:sides} yields
\begin{equation}
 A y_{Ts_N}^m\sim f_+(y_{Ts_N})-f_-(y_{Ts_N})\sim 2T s_N,\qquad
 |a_N-p|\sim y_{Ts_N}\sim (2T s_N/A)^{1/m}.
\end{equation}
Thus, the distance to the singularity is of order $N^{-1/4}$ for a
quadratic gap and $N^{-1/3}$ for a $(3,2)$-cusp. Even if the two
graphs have the same leading term, it is the order of their
\emph{difference} which determines this distance. For fixed $T$,
neither limiting kernel depends on this order.

\smallskip
\noindent\emph{Decay of the one-point function.}
In the half-plane case, the inverse-square decay below goes back to
Jancovici's computation for a plasma with a permeable boundary
\cite{J84} (see also Forrester and Honner \cite[(5.38)--(5.39)]{FH}).
Ameur, Kang, and Seo \cite[discussion following Theorem~1.3]{AKS}
obtained the same decay by sending the confinement parameter to zero
in the limiting one-point function. By \cref{th:main}, we may let
$\lambda_N\to0$ simultaneously with $N\to\infty$. In
\cref{cor:tails}, we let $r\to\infty$ \emph{after} taking the
microscopic limit $N\to\infty$.

\begin{cor}\label[cor]{cor:tails}
Suppose $b\defeq\sup I<\infty$, and let $q_\lambda(x)\defeq\cK_\lambda(x,x)$.
As $r\to\infty$,
\begin{equation}\label{eq:tail}
 q_\lambda(b+r)\sim
 \begin{cases}
   \displaystyle\frac{e^{2b^2}}{4J_\lambda(2b)}
                       \frac{e^{-2\lambda r^2}}{r},&0<\lambda<\infty,\\[6pt]
   \displaystyle\frac1{4r^2},&\lambda=0 .
 \end{cases}
\end{equation}
The analogous assertion holds at a finite left endpoint by reflection.
For bounded $I$, we have $\int_\R q_\lambda(x)\dd x=|I|$ for every
$0\le\lambda\le\infty$, with $|I|$ denoting length.
\end{cor}
\begin{proof}
Let $L\defeq 2(b-\inf I)\in(0,\infty]$. Substituting $t=2b-u$
in \eqref{eq:kernel}, we obtain, for $\lambda<\infty$,
\begin{equation}
 q_\lambda(b+r)=\frac{e^{-2\lambda r^2}}2\int_0^L e^{-2ru}H_\lambda(u)\dd u,
 \qquad H_\lambda(u)\defeq\frac{e^{2b^2-2bu}}{J_\lambda(2b-u)}.
\end{equation}
By \eqref{eq:compareJ} and \eqref{eq:twoJ},
$H_\lambda(u)\le C_I e^{-u^2/2}$. For $\lambda>0$, $H_\lambda$ is
continuous at zero. Changing variables $v=2ru$ and using
dominated convergence, we obtain
\begin{equation}
 4r e^{2\lambda r^2}q_\lambda(b+r)
   =\int_0^{2rL}e^{-v}H_\lambda(v/(2r))\dd v
   \longrightarrow H_\lambda(0)=\frac{e^{2b^2}}{J_\lambda(2b)}.
\end{equation}
For $\lambda=0$, we have instead
\begin{align}
 H_0(u)^{-1}
 &=\int_\R e^{-2uh-2h^2+2d_I(b+h)^2}\dd h\notag\\
 &=\frac1{2u}+\int_{-\infty}^0 e^{-2uh-2h^2+2d_I(b+h)^2}\dd h
 =\frac1{2u}+O_I(1) \qquad (u\downarrow0).
\end{align}
Indeed, if $I$ has a finite left endpoint, the exponent for $h<-L/2$
is $2(L-u)h+L^2/2$, and otherwise the last integral has Gaussian
decay at $-\infty$. In particular, $H_0(u)\le2u$ on $(0,L)$ and
$H_0(u)\sim 2u$ as $u\downarrow0$. With the same change of variables,
\begin{equation}
      4r^2q_0(b+r)=\int_0^{2rL}e^{-v}rH_0(v/(2r))\dd v
                    \longrightarrow\int_0^\infty ve^{-v}\dd v=1.
\end{equation}
Finally, integrating \eqref{eq:kernel} on the diagonal and applying
Tonelli's theorem gives, for bounded $I$,
\begin{equation}
 \int_\R q_\lambda(x)\dd x
  =\frac12\int_{2I^\circ}\frac1{J_\lambda(t)}
       \left(\int_\R e^{2tx-x^2}m_\lambda(x)\dd x\right)\dd t=|I|.
 \qedhere
\end{equation}
\end{proof}

\section{Compactness and identification of the limiting space}\label{sec:compact}

We turn to the proof of \cref{th:main}. In this section, we prove
an upper bound for the norm of point evaluation on the space of
rescaled weighted polynomials. The difficulty is to control the
polynomials outside the droplet given only an $L^2$ bound on the
droplet. After identifying the limit of the rescaled equilibrium
potential, we use a Dirichlet integral estimate to obtain the growth
bound which yields the restriction on the Fourier support described
in \cref{ssec:method}.

\subsection{The equilibrium potential in microscopic coordinates}\label{sec:pot}

We write $E=\C$ for the unrestricted equilibrium problem and $E=D$
for the local droplet problem \eqref{eq:local}. We recall that
\begin{equation}\label{eq:vari}
 \ph\le Q\quad dA\text{-a.e.\ on }E,\qquad
 \ph=Q\quad \sigma\text{-a.e.}
\end{equation}
Indeed, for any compactly supported probability measure $\nu$ on $E$
for which the energies and cross term are finite, we have by
\eqref{eq:eq} and \eqref{eq:pot},
\begin{align}
 0 &\le \left.\frac{d}{dt}\right|_{t=0^+}
          \cE_Q((1-t)\sigma+t\nu)\notag\\
   &=\int_E\left(Q(Z)-2\int_E\log|Z-W|\dd\sigma(W)\right)
             d(\nu-\sigma)(Z)
    =\int_E(Q-\ph)\dd\nu.
\end{align}
Taking for $\nu$ normalized restrictions of $\sigma$, which has finite
logarithmic energy, we find $Q-\ph\ge0$ $\sigma$-a.e., hence equality
by \eqref{eq:pot}. Taking for $\nu$ normalized area on bounded subsets
of $E$ on which $Q$ is bounded, we obtain the first assertion in
\eqref{eq:vari} by local integrability of the logarithm. In particular,
\begin{equation}\label{eq:trivial}
              w_N\le e^{-N\ph}\quad dA\text{-a.e.\ on }\C.
\end{equation}

In the unrestricted case, $\ph-Q$ is upper semicontinuous and vanishes
on a dense subset of $D$. Hence, $\ph\ge Q$ on $D$ and $\ph=Q$
$dA$-a.e.\ on $D$. In particular, $\inf_D\ph>-\infty$. If $Z\notin D$
and $Z_0$ is a nearest point in $D$, then $|Z_0-W|\le2|Z-W|$ for
$W\in D$, whence $\ph(Z)\ge\ph(Z_0)-2\log 2$. Thus, $\ph$ is bounded
from below and locally bounded from above. For a local droplet, the
same assertions and continuity follow from \eqref{eq:local}.

For finite $\lambda_N$, \eqref{eq:growth} and \eqref{eq:pot} imply
that $Q^{(\lambda_N)}(Z)\ge(1+\eps\lambda_N)\log|Z|^2-O_N(1)$ at
infinity for some $\eps>0$. Together with \eqref{eq:trivial}, this
implies that all polynomials of degree $<N$ belong to $L^2(w_NdA)$.
For hard confinement this follows by compactness of $D$. Their
norms are nonzero for nonzero polynomials since $D$ has positive
area near $p$ by \eqref{eq:area}.

\begin{lem}\label[lem]{lem:density}
In the unrestricted case, there is a neighborhood of $\partial D$
in which $\ph=Q$ on $D$ and
\begin{equation}\label{eq:density}
 d\sigma=\ind_D\Delta Q\dA,\qquad
 \Delta_0\ph=4\ind_D\Delta Q.
\end{equation}
In both cases, \eqref{eq:density} holds near $p$, where
$\ph\in C^{1,\alpha}_{\loc}$ for every $0<\alpha<1$ and
$\ph=Q$ $dA$-a.e.\ on $D$.
\end{lem}
\begin{proof}
In the unrestricted case, the submean inequality and \eqref{eq:vari}
imply $\ph\le Q$ pointwise wherever $Q$ is continuous, yielding the
asserted equality. For $Z_0\in D$ sufficiently close to $\partial D$
and $r$ sufficiently small, uniformly in $Z_0$, averaging
\eqref{eq:pot} on $\partial B_{2r}(Z_0)$, we find
\begin{align}
 2\log 2\,\sigma(B_r(Z_0))
 &\le 2\int_{|W-Z_0|<2r}\log\frac{2r}{|W-Z_0|}\dd\sigma(W)\notag\\
 &=\frac1{2\pi}\int_0^{2\pi}\ph(Z_0+2re^{\ii\theta})\dd\theta
     -\ph(Z_0)\le C r^2 .\label{eq:jensen}
\end{align}
For the last inequality we used $\ph(Z_0)=Q(Z_0)$, the pointwise bound
$\ph\le Q$ on the circle, and cancellation of the first-order term
in the Taylor expansion of $Q$ about $Z_0$.
If $B_r(Z)$ meets $D$ at $W$, then $B_r(Z)\subset B_{2r}(W)$.
Hence, $\sigma$ has bounded density in a smaller neighborhood of
$\partial D$.
Since $\Delta_0\ph=4\pi\sigma$ in distributions with respect to
Lebesgue measure, interior elliptic regularity gives
$\ph\in W^{2,q}_{\loc}$ there for every $1<q<\infty$.
The asserted regularity follows by Sobolev embedding.

Recall that the weak gradient of a Sobolev function vanishes a.e.\
on its zero set, as follows by restriction to almost every coordinate
line. Applying this fact successively to $\ph-Q$ and its first
derivatives, we obtain $D^2\ph=D^2Q$ a.e.\ on $D$ in this neighborhood.
Since $\ph$ is harmonic in $D^c$, \eqref{eq:density} follows.

For a local droplet, \eqref{eq:density} follows from \eqref{eq:local},
and the same elliptic estimates apply. Since $\Delta Q>0$ near $p$,
the measures $\sigma$ and $\ind_D dA$ are mutually absolutely continuous
there. The desired equality now follows from \eqref{eq:vari}.
\end{proof}

\smallskip
\noindent\emph{Removal of the harmonic part.}
Let $\tau_N=s_N e^{\ii\theta_N}$. The holomorphic polynomial
\begin{equation}\label{eq:gauge}
 H_N(z)=N\left(\tfrac12 Q(a_N)+\partial Q(a_N)\tau_N z
                  +\tfrac12\partial^2 Q(a_N)\tau_N^2 z^2\right)
\end{equation}
removes the constant, linear and harmonic quadratic terms at the center.
Write
\begin{equation}\label{eq:respot}
 V_N=NQ\circ \zeta_N-2\Rea H_N,\qquad
 \Psi_N=N\ph\circ \zeta_N-2\Rea H_N.
\end{equation}
The first expression is needed only on fixed compact sets for large
$N$, where by Taylor's formula
\begin{equation}
 V_N(z)=Ns_N^2\,\Delta Q(a_N)|z|^2+o(1)
       =\frac{\Delta Q(a_N)}{c}|z|^2+o(1)\longrightarrow |z|^2
\end{equation}
locally uniformly, since the second derivatives of $Q$ are continuous
in a neighborhood of $p$.

\begin{lem}\label[lem]{lem:limit}
Under \eqref{eq:area} one has
\begin{equation}\label{eq:limit}
     \Psi_N(z)\longrightarrow \Psi(z)\defeq |z|^2-2d_I(\Rea z)^2
              \qquad\text{locally uniformly on }\C .
\end{equation}
Moreover $M_N(z)\defeq e^{2\Rea H_N(z)}w_N(\zeta_N(z))$ converges to
$m_\lambda$ in $L^1_{\loc}$, locally uniformly for $\lambda<\infty$.
The $M_N$ are locally uniformly essentially bounded for large $N$.
\end{lem}
\begin{proof}
Fix $R>0$. By \cref{lem:density} and \eqref{eq:area}, on $B_R$
we have, for $N$ sufficiently large,
\begin{equation}\label{eq:deltan}
 \Delta_0\Psi_N=\frac4c\ind_{D_N}\Delta Q\circ \zeta_N
          \longrightarrow 4\ind_{S_I}\quad\text{in }L^1,
 \qquad
 \Psi_N=V_N\quad\text{a.e. on }D_N .
\end{equation}
The convergence of $\Delta_0\Psi_N$ by itself gives no control on
the harmonic part of $\Psi_N$. To estimate the latter, let $\mu_N$ be
the pushforward of $2N\sigma$ by $\zeta_N^{-1}$. It has mass
$2N$ and uniformly bounded density on $|w|<\eta/s_N$ for some
$\eta>0$. Up to a real harmonic polynomial $P_N$ of degree at most
two, $\Psi_N$ equals
\begin{equation}\label{eq:subtraction}
 \int\left[\log|z-w|-\ind_{\{|w|\ge1\}}
       \left(\log|w|-\Rea\left(\frac zw+\frac{z^2}{2w^2}\right)\right)
       \right]\dd\mu_N(w).
\end{equation}
Taking $R\ge1$ and $N$ sufficiently large that $2R<\eta/s_N$,
we estimate \eqref{eq:subtraction} for $|z|\le R$. Since $\mu_N$ has
uniformly bounded density on $B_{2R}$ and the logarithm is locally
integrable, the contribution of $|w|\le 2R$ is $O_R(1)$. On the
complement, the integrand is $O_R(|w|^{-3})$ by Taylor's formula, and
\begin{equation}
 \int_{|w|>2R}\frac{d\mu_N(w)}{|w|^3}
 \le C\int_{2R}^{\eta/s_N}\frac{dr}{r^2}
       +2N\left(\frac{s_N}{\eta}\right)^3\le C_R .
\end{equation}
This bounds \eqref{eq:subtraction} uniformly on $B_R$.

Fix a disc $B$ of positive radius with $\overline B\subset S_I^\circ$. On
$E_N=B\cap D_N$ we now have $|P_N|\le C_B$ almost everywhere by
\eqref{eq:deltan}, and $|B\setminus E_N|\to0$. For polynomials of
degree at most two, $\|P\|_{L^\infty(B)}\le C_B\|P\|_{L^1(B)}$.
Consequently,
\begin{equation}
 \|P_N\|_{L^\infty(B)}
 \le C_B\|P_N\|_{L^1(E_N)}
        +C_B|B\setminus E_N|\|P_N\|_{L^\infty(B)} .
\end{equation}
Absorbing the last term into the left-hand side, we conclude that the
coefficients of $P_N$ are bounded uniformly in $N$.

We have proved that $\Psi_N$ is locally uniformly bounded. By
\eqref{eq:deltan} and interior elliptic estimates, for each $R>0$
and $1<q<\infty$, we have
\begin{equation}
 \|\Psi_N\|_{W^{2,q}(B_R)}
 \le C_{R,q}\big(\|\Psi_N\|_{L^q(B_{2R})}
              +\|\Delta_0\Psi_N\|_{L^q(B_{2R})}\big)\le C'_{R,q}
\end{equation}
for $N$ sufficiently large depending on $R$. By compactness and a
diagonal extraction, every subsequence admits a further subsequence
converging locally uniformly. Let $\widetilde\Psi$ be a subsequential limit.
Multiplying the identity $\Psi_N=V_N$ on $D_N$ by $\ind_{D_N}$ and
passing to the limit in $L^1_{\loc}$ along this subsequence, we find
\begin{equation}
                \ind_{S_I}(\widetilde\Psi-|\cdot|^2)=0 .
\end{equation}
Since $d_I^2$ is $C^1$ and piecewise quadratic, with second derivative
$2\ind_{\R\setminus I}$ a.e., we have
$\Delta_0\Psi=4\ind_{S_I}=\Delta_0\widetilde\Psi$ in distributions.
It follows that $\widetilde\Psi-\Psi$ is
harmonic on $\C$ and vanishes on the nonempty open set $S_I^\circ$.
This proves \eqref{eq:limit} for the whole sequence.

If $\lambda_N<\infty$, then on any fixed compact set, for $N$
sufficiently large,
\begin{equation}
          M_N=e^{-\Psi_N-\lambda_N(V_N-\Psi_N)}.
\end{equation}
This proves the assertion for $\lambda<\infty$. For $\lambda=\infty$,
we cannot deduce from $V_N-\Psi_N=o(1)$ on $S_I$ that
$\lambda_N(V_N-\Psi_N)=o(1)$, even if $\lambda_N$ is finite for
every $N$. Instead, by \eqref{eq:trivial} and \eqref{eq:deltan},
$0\le M_N\le e^{-\Psi_N}$ a.e., with $M_N=e^{-V_N}$ a.e.\ on
$D_N\cap B_R$. Consequently,
\begin{equation}
 \int_{S_I\cap B_R}|M_N-e^{-V_N}|\dA
 \le C_R|(S_I\setminus D_N)\cap B_R|\xrightarrow[N\to\infty]{}0.
\end{equation}
On a compact set $K\subset S_I^c$, we have $V_N-\Psi_N\ge c_K>0$
for $N$ sufficiently large. Hence, for finite $\lambda_N$,
$\int_K M_N\dA\le C_K e^{-c_K\lambda_N}$, while for $\lambda_N=\infty$
this integral is bounded by $C_K|D_N\cap K|$. Both bounds tend to
zero along the respective subsequences. Since $|\partial S_I|=0$
and the $M_N$ are locally uniformly bounded, this proves the claim.
\end{proof}

\subsection{A Dirichlet integral estimate for weighted polynomials}\label{sec:energy}

Given a polynomial $P$ of degree $<N$ such that
$\int_\C |P|^2w_N\dA\le1$, we set
\begin{equation}\label{eq:f}
 f_N(z)\defeq s_N P(\zeta_N(z)) e^{-H_N(z)},\qquad
 \int_\C |f_N|^2M_N\dA\le1 .
\end{equation}
By the change of variables $Z=\zeta_N(z)$ and \eqref{eq:respot},
\begin{equation}
  \int_\C|f_N|^2 M_N\dA=\int_\C|P|^2 w_N\dA,\qquad
  |f_N|e^{-\Psi_N/2}=s_N |P\circ\zeta_N|e^{-N\ph\circ\zeta_N/2}.
\end{equation}
We denote by $\cP_N$ the image of the space of polynomials of degree
$<N$ under this isometry.

\begin{prop}\label[prop]{prop:compact}
There exist $C,A>0$, independent of $N,\lambda_N,P$, such that for
every compact $K\subset\C$ and every $N$ sufficiently large depending
on $K$, the functions in \eqref{eq:f} satisfy, for every $z\in K$,
\begin{equation}\label{eq:growthf}
       |f_N(z)|e^{-\Psi_N(z)/2}\le C(2+|z|)^A .
\end{equation}
The estimate \eqref{eq:growthf} only requires
$\int_D |P|^2 e^{-NQ}\dA\le1$. The functions satisfying \eqref{eq:f}
form a normal family, and every locally uniform subsequential limit $f$
as $N\to\infty$ is entire and satisfies
\begin{equation}\label{eq:growthlimit}
 |f(z)|e^{-\Psi(z)/2}\le C(2+|z|)^A,\qquad
 \int_\C |f|^2 m_\lambda\dA\le1.
\end{equation}
\end{prop}

\begin{proof}
We first prove \eqref{eq:growthf} assuming only
$\int_D |P|^2e^{-NQ}\dA\le1$. This bound follows from \eqref{eq:f}
since $w_N=e^{-NQ}$ a.e.\ on $D$.

\smallskip
\noindent\emph{Truncation.} We would like to estimate the Dirichlet
integral of
\begin{equation}\label{eq:v}
 v_N(z)=\log^+\left(C_0^{-1}s_N |P(\zeta_N(z))|
                         e^{-N\ph(\zeta_N(z))/2}\right).
\end{equation}
Here, $\log^+u\defeq\max(\log u,0)$, with $\log^+0=0$. For a local
droplet, we take $C_0=1$. In the unrestricted equilibrium problem,
$\sigma$ may be singular in the interior of $D$, and we first modify
$v_N$ there.

Let $d>0$ be sufficiently small that \cref{lem:density} applies in the
$3d$-neighborhood of $\partial D$. If $Z\in D$ and
$d\le\dist(Z,\partial D)\le2d$, then for $N$ sufficiently large,
$B_{s_N}(Z)$ lies in the intersection of this neighborhood with $D$.
Applying the submean inequality to the squared modulus of the holomorphic
function $W\mapsto P(W)e^{-N(Q(Z)/2+\partial Q(Z)(W-Z))}$, we find
\begin{align}
 s_N^2|P(Z)|^2 e^{-NQ(Z)}
 &\le\int_{B_{s_N}(Z)} |P(W)|^2
      e^{-N(Q(Z)+2\Rea(\partial Q(Z)(W-Z)))}\dA(W)\notag\\
 &\le C\int_{B_{s_N}(Z)} |P(W)|^2e^{-NQ(W)}\dA(W)\le C .
\end{align}
In the second line, we used Taylor's formula and $N|W-Z|^2\le1/c$.
Since $\ph(Z)=Q(Z)$, taking $C_0\ge1$ sufficiently large, independently
of $N$, we obtain $v_N(\zeta_N^{-1}(Z))=0$ throughout this region.
Hence, we may set $v_N=0$ on the preimage of
$\{Z\in D:\dist(Z,\partial D)\ge3d/2\}$ without introducing a
discontinuity.

\smallskip
\noindent\emph{Estimate of the Dirichlet integral.}
Observe that $v_N$ is locally Lipschitz, since it vanishes near every
zero of $P\circ\zeta_N$ and $\ph$ is locally $C^{1,\alpha}$ wherever
we use \eqref{eq:v}. The degree constraint implies that $v_N$ has
compact support. Indeed, since $\ph(Z)=2\log|Z|+O(1)$ at infinity,
$|P(Z)|e^{-N\ph(Z)/2}=O_{N,P}(|Z|^{-1})$. Let $\rho_N$ denote the density of
$\frac12\Delta_0\Psi_N$ with respect to Lebesgue measure in the region
where \eqref{eq:v} is retained, extended by zero elsewhere. We claim
that, in the sense of distributions,
\begin{equation}\label{eq:lapv}
 0\le\rho_N\le C\ind_{D_N},\qquad
                  \Delta_0 v_N\ge-\rho_N .
\end{equation}
The first assertion follows from \eqref{eq:density} near $\partial D$
and harmonicity of $\ph$ outside $D$, or directly from \eqref{eq:local}
for a local droplet. For the second, observe that wherever \eqref{eq:v}
is used,
\begin{equation}
 v_N+\frac N2\ph\circ\zeta_N
   =\max\left\{\frac N2\ph\circ\zeta_N,\,
                \log(C_0^{-1}s_N |P\circ\zeta_N|)\right\}
\end{equation}
is subharmonic. Since $v_N$ vanishes in a neighborhood of the boundary of
the region where we modified it, the inequality holds on all of $\C$.

Testing \eqref{eq:lapv} against $v_N$, which is justified by
approximating $v_N$ uniformly and in $W^{1,2}$ by nonnegative smooth
functions of compact support, we find
\begin{align}
 \int_\C|\nabla v_N|^2\dA
 &\le\int_\C v_N\rho_N\dA\notag\\
 &\le C\int_{D_N}s_N^2|P(\zeta_N(z))|^2e^{-NQ(\zeta_N(z))}\dA(z)
 = C\int_D |P|^2 e^{-NQ}\dA\le C .\label{eq:energy}
\end{align}
In the second inequality, we used $\log^+u\le u^2$ and
$\ph\circ\zeta_N=Q\circ\zeta_N$ $\rho_N dA$-a.e. Indeed, $\rho_N dA$
is dominated by the pushforward of $2N\sigma$ by $\zeta_N^{-1}$,
so the equality follows from \eqref{eq:vari}. This distinction matters
for a local droplet if $\Delta Q$ vanishes on a set of positive area.

\smallskip
\noindent\emph{Pointwise estimate.} Denoting by $v_{B'}$ the average
of $v$ over a disc $B'$, we obtain from the Poincar\'e inequality
and \eqref{eq:energy},
\begin{equation}\label{eq:bmo}
 \frac1{|B'|}\int_{B'}|v_N-(v_N)_{B'}|\dA
       \le C\|\nabla v_N\|_{L^2(B')}\le C
\end{equation}
independently of the radius. To bound one such average, let
$B=B_\delta(z_*)$ and $E_N=B\cap D_N$ be as in the proof of
\cref{lem:limit}. By \eqref{eq:deltan} and the bound on the norm of
$P$ on $D$, $\int_{E_N}v_N\dA\le C$. Consequently,
\begin{equation}
 |E_N|(v_N)_B\le\int_{E_N}v_N\dA+\int_B|v_N-(v_N)_B|\dA\le C_B.
\end{equation}
Since $|E_N|\to|B|>0$, we conclude that $(v_N)_B\le C$.

If $B'\subset B''$ and $|B''|\le4|B'|$, then by \eqref{eq:bmo},
\begin{equation}
 |(v_N)_{B'}-(v_N)_{B''}|
 \le\frac4{|B''|}\int_{B''}|v_N-(v_N)_{B''}|\dA\le C.
\end{equation}
Given $z\in\C$, let $k$ be the least nonnegative integer such that
$2^k\delta\ge|z-z_*|$. Both $B_{2^k\delta}(z)$ and $B_{2^k\delta}(z_*)$
are contained in $B_{2^{k+1}\delta}(z_*)$. Applying the preceding
inequality successively at radii $2^j\delta$, $0\le j\le k$, about
each center, we obtain
\begin{equation}
 (v_N)_{B_\delta(z)}\le (v_N)_B+C(2k+2)
                     \le C'(1+\log(2+|z|)).
\end{equation}
By \eqref{eq:lapv}, $w\mapsto v_N(w)+C|w-z|^2$ is subharmonic
for $C$ sufficiently large. The submean inequality gives
$v_N(z)\le(v_N)_{B_\delta(z)}+C\delta^2$. Since $a_N\to p$, on
any fixed compact set \eqref{eq:v} holds for all sufficiently large
$N$. Exponentiating yields \eqref{eq:growthf}.

By \eqref{eq:growthf}, \eqref{eq:limit}, and Montel's theorem, the
$f_N$ form a normal family. If $f_N\to f$ locally uniformly along a
subsequence, we obtain the first bound in \eqref{eq:growthlimit} by
passing to the limit in \eqref{eq:growthf}. Along this subsequence,
\cref{lem:limit} gives
\begin{equation}
 \int_{B_R}|f|^2m_\lambda\dA
      =\lim_{N\to\infty}\int_{B_R}|f_N|^2M_N\dA\le1 .
\end{equation}
Letting $R\to\infty$ gives the second assertion of \eqref{eq:growthlimit}.
\end{proof}

\subsection{Identification of the limiting space}\label{sec:Fourier}

Multiplying $f$ in \eqref{eq:growthlimit} by $e^{z^2/2}$, we obtain
a function of at most polynomial growth on vertical lines and at most
exponential growth in the horizontal direction past either finite
endpoint of $I$. The following version of the Paley--Wiener theorem
identifies the corresponding space of entire functions.

For $b$ measurable on $2I^\circ$, let
\begin{equation}\label{eq:transform}
  \mathcal B b(z)=\frac{e^{-z^2/2}}{\sqrt{2\pi}}
                     \int_{2I^\circ}e^{tz}b(t)\dd t,
  \qquad
  \|b\|_{\lambda}^2=\frac1\pi\int_{2I^\circ}|b(t)|^2 J_\lambda(t)\dd t.
\end{equation}
By \eqref{eq:compareJ} and \eqref{eq:twoJ} one has
$J_\lambda(t)\ge c_I e^{t^2/2}$ on $2I^\circ$. The integral in
\eqref{eq:transform} therefore defines an entire function for finite
$\|b\|_\lambda$, and evaluation is bounded uniformly on compact sets.
We denote the image of this Hilbert space by $\cH_\lambda$.
For $I=[-T,T]$ and $\lambda=1,\infty$, these are precisely the
spaces of Ameur \cite[Theorems~1.3 and~1.5]{A} after rotation by
$\pi/2$. Here we need to allow for the polynomial loss in
\eqref{eq:growthlimit} (cf.~\cite[Lemmas~3.1 and~4.2]{A}).

\begin{lem}\label[lem]{lem:spectrum}
The map $\mathcal B$ is an isometry into $L^2(m_\lambda dA)$.
Every \emph{entire} function $f$ satisfying \eqref{eq:growthlimit}
belongs to its image.
The reproducing kernel of $\cH_\lambda$ is
\begin{equation}\label{eq:analyticK}
 L_\lambda(z,w)=\frac{e^{-(z^2+\bar w^2)/2}}2
           \int_{2I^\circ}\frac{e^{t(z+\bar w)}}{J_\lambda(t)}\dd t .
\end{equation}
\end{lem}
\begin{proof}
We take the unitary Fourier transform in $y$ with phase $e^{-\ii yt}$.
For $f=\mathcal B b$, the transform of
$g(z)=e^{z^2/2}f(z)$ on each line $x+\ii\R$ is $e^{tx}b(t)$,
with $b$ extended by zero. By Plancherel and Tonelli,
\begin{align}
 \int_\C |f|^2 m_\lambda\dA
 &=\frac1\pi\int_\R e^{-x^2}m_\lambda(x)
                  \int_\R |g(x+\ii y)|^2\dd y\dd x\notag\\
 &=\frac1\pi\int_{2I^\circ}|b(t)|^2
       \left(\int_\R e^{2tx-x^2}m_\lambda(x)\dd x\right)\dd t
   =\|b\|_\lambda^2 .\label{eq:iso}
\end{align}
Taking the inner product linear in the first variable, we have
$\mathcal B b(w)=\langle b,k_w\rangle_\lambda$, where
\begin{equation}
 k_w(t)\defeq\sqrt{\frac\pi2}\,\frac{e^{-\bar w^2/2+t\bar w}}{J_\lambda(t)}.
\end{equation}
Hence, $L_\lambda(z,w)=\mathcal B k_w(z)$, giving \eqref{eq:analyticK}.

Conversely, for an entire $f$ as in \eqref{eq:growthlimit} we have
\begin{equation}\label{eq:fourierbound}
 |g(x+\ii y)|\le C(2+|x|+|y|)^A e^{x^2-d_I(x)^2}.
\end{equation}
In particular, $x\mapsto g(x+\ii\cdot)$ is continuous with values
in $\mathcal S'(\R)$. Taking the partial Fourier transform in $y$ of
the Cauchy--Riemann equation $\partial_xg=-\ii\partial_yg$ gives
$\partial_x\widehat g=t\widehat g$. Testing against compactly supported
functions of $t$, we obtain $\partial_x(e^{-tx}\widehat g)=0$, whence
\begin{equation}\label{eq:fourier}
      \widehat g(x,t)=e^{tx}b(t),\qquad b=\widehat g(0,\cdot)
                    \quad\text{in }\mathcal D'(\R).
\end{equation}
Since $m_\lambda(z)=e^{-|z|^2}$ on $S_I$, by \eqref{eq:growthlimit},
\begin{equation}
 \int_I e^{-2x^2}\int_\R |g(x+\ii y)|^2\dd y\dd x
     =\pi\int_{S_I}|f|^2m_\lambda\dA\le\pi .
\end{equation}
Thus, for a.e.\ $x\in I$, $\widehat g(x,\cdot)\in L^2(\R)$. Fixing
one such $x$ in \eqref{eq:fourier}, we see that $b\in L^2_{\loc}(\R)$.
In particular, there can be no singular contribution at the endpoints
of $2I$.

Suppose $b_+=\sup I$ is finite. For
$\eta\in C_c^\infty((2b_++\eps,\infty))$, $\eps>0$, we have
\begin{equation}
       \langle b,\eta\rangle
              =\langle\widehat g(x,\cdot),e^{-tx}\eta(t)\rangle.
\end{equation}
For $x>0$ the Fourier transform of the test function on the right is
bounded in modulus by
$C_{\eta,k}(1+x)^k(1+|y|)^{-k}e^{-(2b_++\eps)x}$, by integration
by parts. Since $x^2-d_I(x)^2=2b_+x-b_+^2$ for $x>b_+$,
we obtain from \eqref{eq:fourierbound}, for $k>A+1$ and $x$
sufficiently large,
\begin{equation}
 |\langle b,\eta\rangle|
 \le C_{\eta,k}(1+x)^{A+k}e^{-\eps x}
       \int_\R (1+|y|)^{A-k}\dd y\longrightarrow0 .
\end{equation}
Hence, $b$ vanishes on $(2b_+,\infty)$. If $\inf I>-\infty$, we
apply the same argument to $g(-z)$, for which $I$ and $b(t)$ are
replaced by $-I$ and $b(-t)$, respectively. This gives the vanishing
of $b$ on $(-\infty,2\inf I)$, whence $\supp b\subset 2I$.
By \eqref{eq:fourier} and Plancherel, the computation \eqref{eq:iso}
now applies to $b$ and yields $\|b\|_\lambda\le1$. Fourier inversion
on a.e.\ vertical line in $S_I$ gives $f=\mathcal B b$ a.e.\ there,
hence everywhere by analyticity.
\end{proof}

For the approximation argument in \cref{sec:recovery}, we shall
use the subspace
\begin{equation}\label{eq:core}
  \cD=\{\mathcal B b:b\in C_c^\infty(2I^\circ)\}.
\end{equation}
Since $J_0$ is convex and finite on $2I^\circ$, it is locally bounded
there. By \eqref{eq:compareJ} and \eqref{eq:twoJ}, $J_\lambda$ is
therefore locally bounded above and away from zero on $2I^\circ$.
Truncating $b$ to compact subintervals of $2I^\circ$ and then
mollifying, we obtain the density of $\cD$ in $\cH_\lambda$.
For $b\in C_c^\infty(2I^\circ)$, we also have $\|b\|_0<\infty$.
Since $m_0=e^{-\Psi}$, \eqref{eq:iso} implies
\begin{equation}\label{eq:strong}
             \int_\C |f|^2 e^{-\Psi}\dA<\infty,\qquad f\in\cD.
\end{equation}

\smallskip
\noindent\emph{Upper bound for the norm of point evaluation.}
Let $L^{(N)}$ be the reproducing kernel of $\cP_N$ for the weight $M_N$.
Fix $z\in\C$. Since $\cP_N$ is finite dimensional, there exists
$f_N\in\cP_N$ attaining the supremum
\begin{equation}
 L^{(N)}(z,z)=\sup\{|h(z)|^2:h\in\cP_N,\ \|h\|_{L^2(M_NdA)}\le1\}.
\end{equation}
Along a subsequence realizing the limsup, we may assume by
\cref{prop:compact}, up to a further extraction, that $f_N\to f$
locally uniformly. By \eqref{eq:growthlimit} and \cref{lem:spectrum},
$f$ belongs to the unit ball of $\cH_\lambda$, whence
\begin{equation}\label{eq:upper}
     \limsup_{N\to\infty}L^{(N)}(z,z)=|f(z)|^2\le L_\lambda(z,z).
\end{equation}

\section{Polynomial approximation and convergence of the point processes}\label{sec:recovery}

The bound \eqref{eq:upper} would still hold if all the limits in
\cref{prop:compact} belonged to a proper closed subspace of
$\cH_\lambda$. To obtain the matching lower bound, we approximate
each $f\in\cD$ by rescaled weighted polynomials. To apply H\"ormander's
estimate, we modify $\Psi_N$ by a uniformly bounded function so as
to obtain strict subharmonicity on the annulus where the cutoff
varies. We then deduce convergence of the reproducing kernels,
first on the diagonal and then on $\C^2$, and conclude the proof
of \cref{th:main}.

\subsection{Approximation by weighted polynomials}\label{ssec:approx}

We recall a version of H\"ormander's estimate \cite{H} for which
strict subharmonicity is needed only near the support of the datum.

\begin{lem}\label[lem]{lem:horm}
Let $\Phi$ be subharmonic on $\C$, locally bounded, and suppose
$\Delta_0\Phi\ge a>0$ in distributions on an open neighborhood of
the support of $h\in C_c^\infty(\C)$. There is a distributional
solution of $\bp u=h$ with
\begin{equation}\label{eq:horm}
 \int_\C |u|^2e^{-\Phi}\dA\le\frac4a\int_\C |h|^2e^{-\Phi}\dA.
\end{equation}
\end{lem}
\begin{proof}
We first suppose that $\Phi$ is smooth. Denote by $\langle\cdot,\cdot\rangle_\Phi$
and $\|\cdot\|_\Phi$ the inner product and norm of $L^2(e^{-\Phi}dA)$.
The formal adjoint of $\bp$ is $D_\Phi=-\partial+\partial\Phi$.
Since $[\bp,D_\Phi]=\frac14\Delta_0\Phi$, integration by parts gives,
for $v\in C_c^\infty(\C)$,
\begin{equation}
 \|D_\Phi v\|_\Phi^2=\|\bp v\|_\Phi^2+
             \frac14\int_\C |v|^2\Delta_0\Phi\,e^{-\Phi}\dA
 \ge \frac a4\int_{\supp h}|v|^2e^{-\Phi}\dA .
\end{equation}
By Cauchy--Schwarz,
$|\langle h,v\rangle_\Phi|\le 2a^{-1/2}\|h\|_\Phi\|D_\Phi v\|_\Phi$.
Applying the Riesz representation theorem on the closure of
$D_\Phi C_c^\infty(\C)$, we obtain $u$ such that
$\langle u,D_\Phi v\rangle_\Phi=\langle h,v\rangle_\Phi$ for all
such $v$ and $\|u\|_\Phi\le 2a^{-1/2}\|h\|_\Phi$. The former identity
is precisely $\bp u=h$ in the sense of distributions.

In the general case, we convolve $\Phi$ with a smooth nonnegative radial
approximate identity of compact support at scales decreasing to zero.
By monotonicity of the circular averages, the resulting $\Phi_j$
decrease pointwise to $\Phi$. For $j$ large they satisfy the same
lower bound on $\Delta_0\Phi_j$ in a smaller neighborhood of $\supp h$.
The corresponding solutions $u_j$ satisfy, for fixed $k$ and $j\ge k$
sufficiently large,
\begin{equation}
 \int_\C |u_j|^2 e^{-\Phi_k}\dA
 \le \int_\C |u_j|^2e^{-\Phi_j}\dA
 \le\frac4a\int_\C |h|^2 e^{-\Phi}\dA .
\end{equation}
By a diagonal extraction, we obtain a weak limit in each of the spaces
$L^2(e^{-\Phi_k}dA)$. These limits all agree as distributions and
solve the desired equation. Weak lower semicontinuity followed by
monotone convergence as $k\to\infty$ gives \eqref{eq:horm}.
\end{proof}

\smallskip
\noindent\emph{Construction of the approximating polynomials.}
Let $\chi_R$ be smooth, identically one on $B_R$, supported in
$B_{2R}$, with $0\le\chi_R\le1$ and $|\nabla\chi_R|\le C/R$.
Write $A_R=\{R\le|z|\le2R\}$.

\begin{lem}\label[lem]{lem:approx}
There exist $C,R_0>0$ with the following property. For each $R\ge R_0$,
there exists $N_0(R)$ such that for all $N\ge N_0(R)$ and $f\in\cD$,
there exists $h_{N,R}\in\cP_N$ satisfying
\begin{equation}\label{eq:approx}
 \int_\C |h_{N,R}-\chi_R f|^2e^{-\Psi_N}\dA
          \le C\int_{A_R}|f|^2e^{-\Psi_N}\dA .
\end{equation}
The estimate remains true with $M_N$ in place of $e^{-\Psi_N}$
on the left-hand side.
\end{lem}
\begin{proof}
We seek a solution of $\bp u=f\bp\chi_R$ in $L^2(e^{-\Psi_N}dA)$.
Since $\Delta_0\Psi_N=0$ on $D_N^c$, the hypothesis of \cref{lem:horm}
need not hold on $\supp\bp\chi_R$. Adding $\eps|z|^2$ to $\Psi_N$,
however small $\eps>0$, would destroy the degree constraint. Indeed,
after multiplication by $e^{H_N}$, the resulting space would contain
polynomials of \emph{every} degree.

In the proof of \cite[Lemma~3.7]{A}, Ameur adds
$\eps\log(1+|Z-p|^2/\delta_n^2)$ to $n$ times the obstacle, where
$\delta_n$ is the cutoff radius and $0<\eps<1$. Such logarithmic
growth is compatible with the degree constraint. Here we also want
the new weight to be comparable to $e^{-\Psi_N}$ uniformly on $\C$.
To this end, we use the identity
\begin{equation}
 \log\left(1+\frac{R^2}{|z-w|^2}\right)
 =\log\left(1+\frac{|z-w|^2}{R^2}\right)-2\log\frac{|z-w|}{R}.
\end{equation}
The last term cancels the logarithmic growth at infinity at the
expense of introducing a negative Dirac mass at $w$ in the Laplacian.
To absorb this negative mass, we average in $w$ over a subset of
$D_N$ on which $\Delta_0\Psi_N$ is bounded from below by a positive
constant.

More precisely, fix a closed interval $J\subset I^\circ$ of length
$\ell\in(0,\infty)$ and set
\begin{equation}
 E_{N,R}\defeq D_N\cap\{x+\ii y:x\in J,\ |y|\le R/2\}.
\end{equation}
For $R$ large, $J+\ii[-R/2,R/2]\subset B_R\cap S_I$. Thus,
for each such $R$, $\pi|E_{N,R}|\to\ell R$ as $N\to\infty$ by
\eqref{eq:area}. Since $\Delta Q\circ\zeta_N\to c$ uniformly on $B_R$
and $\Psi_N$ is subharmonic on $\C$, we deduce from \eqref{eq:deltan}
that for $N$ sufficiently large depending on $R$,
\begin{equation}
 \pi|E_{N,R}|\ge \frac{\ell R}2,\qquad
 \Delta_0\Psi_N\ge 2\ind_{E_{N,R}}\quad\text{in }\mathcal D'(\C).
\end{equation}
Let $\nu_{N,R}$ be the uniform probability measure on $E_{N,R}$,
with density $\rho_{N,R}=\ind_{E_{N,R}}/(\pi|E_{N,R}|)$ with
respect to Lebesgue measure. We set
\begin{equation}\label{eq:transfer}
 b_{N,R}(z)\defeq\int_\C\log\left(1+\frac{R^2}{|z-w|^2}\right)
                                    \dd\nu_{N,R}(w).
\end{equation}
Since the integrand is locally integrable and $\rho_{N,R}$ is bounded
and compactly supported, $b_{N,R}$ is continuous. Moreover, writing
$z=x+\ii y$, $w=u+\ii v$, we have
\begin{align}
 0\le b_{N,R}(z)
 &\le \frac{2}{\ell R}\int_J\int_{-R/2}^{R/2}
          \log\left(1+\frac{R^2}{(y-v)^2}\right)\dd v\dd u\notag\\
 &\le 2\int_\R\log(1+t^{-2})\dd t<\infty .
\end{align}
Here we used $|z-w|\ge|y-v|$ and the change of variables $t=(v-y)/R$.
By $\Delta_0\log|\cdot|=2\pi\delta_0$,
\begin{equation}\label{eq:curv}
 \Delta_0 b_{N,R}(z)=4R^2\int_\C\frac{\dd\nu_{N,R}(w)}
                                  {(R^2+|z-w|^2)^2}
                       -4\pi\rho_{N,R}(z).
\end{equation}
For $R$ sufficiently large,
$4\pi\rho_{N,R}\le (8\pi/(\ell R))\ind_{E_{N,R}}\le\Delta_0\Psi_N$.
Thus, $\Phi\defeq\Psi_N+b_{N,R}$ is locally bounded and
$\Delta_0\Phi\ge0$ in $\mathcal D'(\C)$. Since $\Psi_N$ is subharmonic
and $b_{N,R}$ is continuous, the averages of $\Phi$ over discs centered
at any $z$ tend to $\Phi(z)$ as the radii tend to zero. Hence, $\Phi$
coincides everywhere with its subharmonic representative.
For $z\in B_{3R}$ and $w\in E_{N,R}$, $|z-w|\le4R$, whence
$\Delta_0\Phi\ge 4/(17^2R^2)$ on $B_{3R}$. As $\supp\bp\chi_R\subset A_R$,
\cref{lem:horm} and the uniform bound on $b_{N,R}$ yield a solution
$u_{N,R}$ of $\bp u_{N,R}=f\bp\chi_R$ satisfying
\begin{align}
 \int_\C |u_{N,R}|^2e^{-\Psi_N}\dA
 &\le C\int_\C |u_{N,R}|^2e^{-\Phi}\dA
 \le CR^2\int_\C |f\bp\chi_R|^2e^{-\Phi}\dA\notag\\
 &\le C\int_{A_R}|f|^2e^{-\Psi_N}\dA .
\end{align}
Since $\bp(\chi_R f-u_{N,R})=0$ in distributions,
$h_{N,R}\defeq\chi_R f-u_{N,R}$ has an entire representative.
Moreover, $h_{N,R}\in L^2(e^{-\Psi_N}dA)$, or equivalently,
\begin{equation}
 \int_\C |e^{H_N(z)} h_{N,R}(z)|^2
                             e^{-N\ph(\zeta_N(z))}\dA(z)<\infty .
\end{equation}
Since $N\ph(\zeta_N(z))=2N\log|z|+O_N(1)$ at infinity, expanding
$e^{H_N(z)}h_{N,R}(z)=\sum_{j\ge0}c_jz^j$ and integrating first in
the angular variable, we find, for some $r_N>0$,
\begin{equation}
             \int_{r_N}^\infty\sum_{j\ge0}|c_j|^2
                       r^{2j-2N+1}\dd r<\infty .
\end{equation}
For $j\ge N-1$, the exponent of $r$ is at least $-1$, so $c_j=0$.
Thus, $e^{H_N}h_{N,R}$ is a polynomial of degree at most $N-2$.
Since $\zeta_N$ is affine and invertible, $h_{N,R}\in\cP_N$. This
proves \eqref{eq:approx}. The last assertion follows from
\eqref{eq:trivial}, which gives $M_N\le e^{-\Psi_N}$ a.e.
\end{proof}

\subsection{Convergence of the reproducing kernels}\label{ssec:kernels}
For the lower bound on the diagonal, fix $z\in\C$, $0\ne f\in\cD$,
and
$R>\max(R_0,|z|+2)$, where $R_0$ is as in \cref{lem:approx}.
For $N\ge N_0(R)$, let $h_{N,R}$ be given by that lemma. Since
$\chi_R=1$ on $B_1(z)$, the submean inequality applied to $h_{N,R}-f$
on this disc, the uniform bound on $\Psi_N$ there, and
\eqref{eq:approx} give
\begin{align}
 |h_{N,R}(z)-f(z)|&\le C_z e_{N,R},\label{eq:ev}\\
 \|h_{N,R}\|_{L^2(M_NdA)}
   &\le \|\chi_R f\|_{L^2(M_NdA)}+e_{N,R},\notag\\
 e_{N,R}^2&=C\int_{A_R}|f|^2e^{-\Psi_N}\dA .\notag
\end{align}
We first let $N\to\infty$ with $R$ fixed and sufficiently large that
$B_R\cap S_I^\circ\ne\emptyset$. By \cref{lem:limit},
\begin{equation}
 \|\chi_R f\|_{L^2(M_NdA)}\longrightarrow\|\chi_R f\|_{L^2(m_\lambda dA)},
 \qquad
 e_{N,R}^2\longrightarrow
 e_R^2\defeq C\int_{A_R}|f|^2e^{-\Psi}\dA .
\end{equation}
Since $f$ is entire and nonzero, the first limit is strictly positive.
Combining \eqref{eq:ev} with
$|h_{N,R}(z)|\le L^{(N)}(z,z)^{1/2}\|h_{N,R}\|_{L^2(M_NdA)}$ yields
\begin{equation}\label{eq:liminf}
 \liminf_N L^{(N)}(z,z)^{1/2}
 \ \ge\ \frac{(|f(z)|-C_z e_R)_+}
                  {\|\chi_R f\|_{L^2(m_\lambda dA)}+e_R}.
\end{equation}
By \eqref{eq:strong}, $e_R\to0$ as $R\to\infty$. Moreover,
$\|\chi_R f\|_{L^2(m_\lambda dA)}\to\|f\|_{L^2(m_\lambda dA)}$
by dominated convergence. Letting $R\to\infty$ in \eqref{eq:liminf},
then taking the supremum over $0\ne f\in\cD$, we obtain by density
\begin{equation}
 \liminf_{N\to\infty} L^{(N)}(z,z)
 \ge \sup_{0\ne f\in\cD}\frac{|f(z)|^2}{\|f\|_{L^2(m_\lambda dA)}^2}
 = L_\lambda(z,z).
\end{equation}

Together with \eqref{eq:upper}, this proves convergence on the
diagonal. We now show that
\begin{equation}\label{eq:analyticconv}
         L^{(N)}(z,w)\longrightarrow L_\lambda(z,w)
                   \quad\text{locally uniformly on }\C^2.
\end{equation}
By Cauchy--Schwarz and \cref{prop:compact}, the $L^{(N)}$ are locally
uniformly bounded. By Montel's theorem applied to $L^{(N)}(z,\bar w)$,
every subsequence admits a locally uniformly convergent subsequence.
If $L$ is the corresponding limit of $L^{(N)}$ and $l(z)\defeq L(z,z)$,
then
\begin{equation}
       \partial_z^j\bar\partial_w^k L(0,0)
                =\partial^j\bp^k l(0),\qquad j,k\ge0.
\end{equation}
Since $l(z)=L_\lambda(z,z)$, the Taylor coefficients of $L(z,\bar w)$
and $L_\lambda(z,\bar w)$ coincide. This proves \eqref{eq:analyticconv}.

\subsection{Convergence of the point processes}\label{ssec:processes}
Let $\rho_{N,k}$ denote the $k$-point function of $\mathcal X_N$, i.e.,
the density with respect to $dA^{\otimes k}$ of the measure
\begin{equation}
       \E\sum_{\substack{1\le j_1,\ldots,j_k\le N\\ j_1,\ldots,j_k
                  \text{ distinct}}}\delta_{(z_{j_1},\ldots,z_{j_k})}.
\end{equation}
Given an orthonormal basis $(p_{j,N})_{j=0}^{N-1}$ of the polynomials
of degree $<N$ in $L^2(w_NdA)$, let
$q_{j,N}\defeq s_N(p_{j,N}\circ\zeta_N)e^{-H_N}$. By \eqref{eq:f},
the $q_{j,N}$ form an orthonormal basis of $\cP_N$. Writing the
Vandermonde determinant in the basis $(p_{j,N})_{j=0}^{N-1}$ and
changing variables, we obtain the joint density of $(z_1,\ldots,z_N)$
with respect to $dA^{\otimes N}$,
\begin{equation}
 \frac1{N!}\left|\det[q_{j-1,N}(z_i)]_{i,j=1}^N\right|^2
 \prod_{i=1}^N M_N(z_i)
 =\frac1{N!}\det[L^{(N)}(z_i,z_j)]_{i,j=1}^N\prod_{i=1}^N M_N(z_i).
\end{equation}
When we expand the squared modulus and integrate, only pairs of
equal permutations contribute, each with integral one. Integrating
instead in the last $N-k$ variables forces the two permutations to
agree there. Summing over the remaining indices by the Cauchy--Binet
formula and multiplying by $N!/(N-k)!$, we obtain
\begin{equation}\label{eq:rho}
 \rho_{N,k}(z_1,\ldots,z_k)=
 \det[L^{(N)}(z_i,z_j)]_{i,j=1}^k\prod_{i=1}^k M_N(z_i).
\end{equation}
By \eqref{eq:analyticconv} and \cref{lem:limit}, the right-hand side
converges in $L^1_{\loc}$ to $\rho_k\defeq\det[\cK_\lambda(z_i,z_j)]_{i,j=1}^k$,
locally uniformly if $\lambda<\infty$. If $\lambda_N=\infty$ for
every $N$, then on each compact set, for $N$ sufficiently large,
$M_N=\ind_{D_N}e^{-V_N}$. Since $V_N\to|\cdot|^2$ locally uniformly,
local uniform convergence of $\ind_{D_N}$ to $\ind_{S_I}$ off
$\partial S_I$ gives local uniform convergence in \eqref{eq:rho}
on $(\C\setminus\partial S_I)^k$, as asserted after \cref{th:main}.
By \cref{lem:spectrum},
\eqref{eq:kernel} is the kernel of the orthogonal projection onto
$\sqrt{m_\lambda}\,\cH_\lambda$ in $L^2(dA)$.

Let $E\subset\C$ be a bounded Borel set. By Hadamard's inequality,
$\rho_{N,k}\le C_E^k$ a.e.\ on $E^k$, uniformly in $k$ and in $N$
sufficiently large, with the conventions $\rho_{N,0}=\rho_0=1$
and $\rho_{N,k}=0$ for $k>N$.

The Janossy density for exactly $k$
points in $E$, normalized to have integral $k!\,\mathbb P(\mathcal X_N(E)=k)$,
is given by
\begin{equation}\label{eq:jan}
 j_{N,k}(\mathbf z)=
 \sum_{l\ge0}\frac{(-1)^l}{l!}
       \int_{E^l}\rho_{N,k+l}(\mathbf z,\mathbf w)\,dA^{\otimes l}(\mathbf w).
\end{equation}
Indeed, given an ordered choice of $k$ points in $E$ and $m$ remaining
points in $E$, the sum over $l$ weights this choice by
$\sum_{l=0}^m(-1)^l\binom ml=\ind_{\{m=0\}}$. Denoting by $j_k$
the right-hand side of \eqref{eq:jan} with $\rho_{k+l}$ in place of
$\rho_{N,k+l}$, we obtain
\begin{align}
 \sum_{k\ge0}\frac{\|j_{N,k}-j_k\|_{L^1(E^k)}}{k!}
 &\le\sum_{k,l\ge0}\frac{\|\rho_{N,k+l}-\rho_{k+l}\|_{L^1(E^{k+l})}}{k!\,l!}
 \xrightarrow[N\to\infty]{}0 .
\end{align}
Here, we used dominated convergence, with summable majorant $2(C_E|E|)^{k+l}/(k!\,l!)$.
It follows that the $j_k$ are nonnegative a.e.\ and
$\sum_{k\ge0}\frac1{k!}\int_{E^k} j_k\,dA^{\otimes k}=1$. They
therefore define a probability on finite configurations in $E$, and
the preceding estimate gives convergence to this probability in total
variation.

These laws are consistent under restriction by passage to the limit.
Exhausting $\C$ by discs thus defines a locally finite point process.
Its $k$-point function on $E^k$ is
\begin{equation}
 \sum_{l\ge0}\frac1{l!}\int_{E^l}j_{k+l}(\mathbf z,\mathbf w)
                       \,dA^{\otimes l}(\mathbf w)=\rho_k(\mathbf z),
\end{equation}
where the equality follows by substituting the series for $j_{k+l}$
and using absolute convergence and the binomial formula. Finally,
convergence of the Laplace functionals on nonnegative functions in
$C_c(\C)$ follows from total variation convergence on their supports,
which yields convergence in law for the vague topology and concludes
the proof of \cref{th:main}.

\end{document}